%% file: main.tex
\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,xcolor,booktabs}
\usepackage{enumitem,needspace,tikz,hyperref,bookmark}
\definecolor{inklink}{RGB}{27,72,108}
\hypersetup{colorlinks=true,allcolors=inklink,bookmarksnumbered=true,bookmarksdepth=2,
  pdftitle={The complexity of subgraph isomorphism: Regular and large-degeneracy patterns},
  pdfsubject={Parameterized algorithms and complexity of graph embeddings},
  pdfkeywords={subgraph isomorphism, parameterized complexity, regular graphs,
  treewidth, degeneracy, clique, induced minors, subspace-evasive sets}}
\setlist{itemsep=2pt,topsep=5pt}
\newtheoremstyle{result}{8pt plus 2pt minus 1pt}{5pt plus 1pt}{\normalfont}{}{\bfseries}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\AddToHook{env/example/before}{\Needspace{5\baselineskip}}
\AddToHook{env/lemma/before}{\Needspace{5\baselineskip}}
\AddToHook{env/theorem/before}{\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\Needspace{5\baselineskip}}
\AddToHook{env/corollary/before}{\Needspace{5\baselineskip}}
\AddToHook{env/proof/before}{\Needspace{2\baselineskip}}
\DeclareMathOperator{\tw}{tw}
\newcommand{\HH}{\mathcal H}
\newcommand{\AAset}{\mathcal A}
\newcommand{\EMB}{\mathrm{Emb}}
\newcommand{\Clique}{\textsc{Clique}}
\newcommand{\W}{\textnormal{W[1]}}
\newcommand{\into}{\hookrightarrow}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\dt}{D_{\ast}}
\newcommand{\UU}{\mathcal U}
\newcommand{\EE}{\mathcal E}
\newcommand{\ad}{\overline d}
\DeclareMathOperator{\Span}{span}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\title{The complexity of subgraph isomorphism: Regular and large-degeneracy patterns}
\author{Contributed by Radu Curticapean, with no claim of authorship}
\date{}
\begin{document}
\begin{center}
{\LARGE The complexity of subgraph isomorphism:\\[2pt]
Regular and large-degeneracy patterns\par}
\medskip
\csname @author\endcsname
\end{center}

\begin{abstract}
Subgraph Isomorphism asks whether a host graph contains a copy of
a given pattern graph as a subgraph. The copy need not be induced.
We parameterize by the number of pattern vertices and restrict the
patterns to a fixed recursively enumerable class.

We prove W[1]-completeness whenever the class has unbounded
degeneracy. For each clique size, our reduction from Clique
can use any prescribed pattern containing a subgraph of sufficiently
large average degree.

For classes of regular patterns we prove a dichotomy. The problem
is fixed-parameter tractable for bounded treewidth and W[1]-complete
for unbounded treewidth. The same dichotomy holds for subdivisions
of regular graphs if, within each component, no replacement path
length is a sum of two or more lengths used there, allowing repetitions.
\end{abstract}

\section{Introduction}\label{sec:intro}

All graphs are finite, simple and undirected. Write $H\into X$ if
there is an injection $V(H)\to V(X)$ taking edges to edges.
For a fixed class $\HH$, the problem $\EMB(\HH)$ of Subgraph Isomorphism asks whether
$H\into X$ on input $(H,X)$, with the promise $H\in\HH$ and parameter
$h=|V(H)|$. No partition of $X$ or restriction on the injection is
part of the input. Copies need not be induced. The \emph{degeneracy} of $H$ is the largest minimum
degree of a nonempty subgraph, with value zero for the empty graph.

\begin{theorem}[Unbounded degeneracy]\label{thm:main}
For every recursively enumerable class $\HH$ of unbounded degeneracy,
$\EMB(\HH)$ is $\W$-complete under deterministic fixed-parameter
many-one reductions.
\end{theorem}

For regular patterns the degeneracy equals the common degree.
Theorem~\ref{thm:main} handles unbounded degrees. A different
argument for bounded degrees completes the classification.

\begin{theorem}[Regular dichotomy]\label{thm:regular}
Let $\HH$ be a recursively enumerable class of graphs.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\HH$ has bounded treewidth, $\EMB(\HH)$ is fixed-parameter
tractable.
\item If the regular connected components occurring in members of
$\HH$ have unbounded treewidth, $\EMB(\HH)$ is $\W$-complete under
deterministic fixed-parameter many-one reductions.
\end{enumerate}
In particular these cases cover every such class of regular patterns.
\end{theorem}

Theorem~\ref{thm:main} requires no closure under subgraphs or
components. In fact we can prescribe the entire pattern.
Write $\ad(F)=2|E(F)|/|V(F)|$ for the average degree of a nonempty graph.

\begin{theorem}[Prescribed pattern]\label{thm:point}
There are computable functions $\beta,f$ and an absolute constant $c$
with the following property. Given $k\ge3$, a graph $H$ with a
subgraph $F$ of average degree at least $\beta(k)$, and an $n$-vertex
graph $G$, one can construct a graph $X$ deterministically in time
$f(k,h)(n+1)^c$ such that
\[
                        K_k\into G\quad\Longleftrightarrow\quad H\into X.
\]
\end{theorem}

\begin{proof}[Deduction of Theorem~\ref{thm:main}]
Let $d$ be the degeneracy of $H$. For nonempty $H$ we have
\[
           d\le \max_{\varnothing\ne F\subseteq H}\ad(F)\le 2d.
\]
For the upper bound remove a vertex of degree at most $d$ repeatedly
in $F$, counting each edge when its first endpoint is removed.
Thus we can enumerate $\HH$ until we find a suitable $H$ for
Theorem~\ref{thm:point}, testing every vertex subset. The search
terminates in time bounded by a computable function of $k$ for the
fixed enumeration. In particular $h$ is bounded in terms of $k$ alone.

Output $(H,X)$. This is a fixed-parameter many-one reduction from
the $\W$-complete problem \Clique~\cite[Corollary~3.2]{df}. It runs
in time $f'(k)(n+1)^c$ for a computable $f'$, with a single output
instance. For $k<3$, first decide the instance directly and replace
it by a fixed yes or no instance with $k=3$.

For membership, send the empty pattern to a fixed yes instance of
\Clique. For $h\ge1$ make one vertex for each assignment of a pattern
vertex to a host vertex. Join two assignments if their sources and
images are distinct and any edge between the sources is respected.
A clique of order $h$ is precisely an embedding.
\end{proof}

\subsection{Scope and earlier results}\label{sec:related}

A graph has the maximum treewidth of its components. Thus part (ii)
applies even when different components are regular of different
degrees, or when the other components are arbitrary. We prove
Theorem~\ref{thm:regular} in Section~\ref{sec:regular}. That section
can be read directly after Theorem~\ref{thm:point}.

The distinction between finding a dense graph \emph{inside} a pattern
and using it as a new pattern is central to the embedding problem.
Chen, Grohe and Lin~\cite[p.~2 of the preprint]{detect-cgl} formulate
the conjecture that unbounded treewidth suffices for $\W$-hardness
and refer to Grohe~\cite{detect-grohe} for its history. For bounded treewidth the problem is
fixed-parameter tractable by work of Plehn and Voigt~\cite{pv}
and by color coding~\cite[Theorem~6.3]{detect-ayz}.
For homomorphisms Grohe's classification~\cite{detect-grohe} uses
the treewidth of the cores. For example,
all bipartite graphs with an edge have the same core $K_2$.

The regular dichotomy is due to the earlier note \emph{Subgraph
detection for regular patterns}~\cite[Theorems~1 and~2(i)]{regular}.
Here the bounded-degree proof simplifies its doubling argument.
Theorem~\ref{thm:main} replaces the large-degree part of that proof
and removes regularity there. It also subsumes the dense bipartite
case of Theorem~2 of that note. Indeed, if the sides have orders
$u\le v$ and the edge density is $\rho$, the average degree is
$2\rho uv/(u+v)\ge\rho u$, which diverges for
$\rho=u^{-o(1)}$ as $u\to\infty$.
The question for general classes of bounded degeneracy and unbounded
treewidth remains open here.

For a concrete example take two copies of $K_{r,r}$ sharing exactly
one vertex, and attach $r^3$ new leaves to that vertex. The average
degree is $(4r^2+2r^3)/(4r-1+r^3)$, tending to two. The degeneracy is
$r$, as witnessed by either copy and by deleting the common vertex
last. The graph is connected and irregular. Theorem~\ref{thm:point}
constructs a host for the entire graph, leaves included.

The regular dichotomy applies, for example, to toroidal grids, which
are $4$-regular. Since $K_{s,t}$ has degeneracy $\min\{s,t\}$,
Theorem~\ref{thm:main} recovers Lin's biclique hardness
\cite[Corollary~1.3 of the preprint]{detect-lin}. Chen, Grohe and
Lin~\cite[Theorems~1.1 and~5.2 of the preprint]{detect-cgl}
proved hardness for ordinary rectangular grids and walls.

\subsection{Why high connectivity helps}\label{sec:guide}

We explain the argument first for a pattern $H$ that is itself highly
vertex-connected. Give each position $x\in V(H)$ a pair of distinct
roles from $[k]=\{1,\ldots,k\}$, using all $\binom{k}{2}$ pairs.
Above a position with roles $i,j$ put candidates proposing an edge
of $G$ between the $i$th and $j$th clique vertices. Edges between
candidates are allowed only over edges of $H$.

There are two obstacles. A copy can skip whole positions, and two
distant positions that mention role $i$ can propose different vertices.
For example a copy of $K_{r,r}$ could fit above a single edge of
$H$ if the two sets of candidates there were joined completely.
We design tests between adjacent candidates so that every highly
connected copy on at most $h$ vertices projects injectively and all
occurrences of every role in the copy agree. For $H$ itself, injectivity forces the copy to visit all
positions. The proposed edges then certify a clique.

When only the average degree is large, Mader's theorem supplies a
highly connected induced subgraph. Its projection may land elsewhere.
We take a largest such subgraph and put all role pairs on \emph{every}
possible image. A separator argument makes these simultaneous
assignments possible. This also handles a dense subgraph in an
arbitrary pattern. Section~\ref{sec:graph} gives the reduction
assuming the tests.

The tests encode a clique by a vector polynomial $Y$ of degree less
than $k$. Each candidate carries three evaluations, two at the roles
and one at a tag identifying its position. We guess a small collection
of polynomial functions of $Y$, then compare candidates using the same
guesses throughout each trial graph. The budget for guesses is the reason
for using vectors with many small coordinates.

Algebraic constructions also occur in reductions using common
neighborhoods, for example the random panchromatic and threshold
graphs of Bukh, Karthik and Narayanan~\cite{random}. Here we need
a deterministic guarantee on a whole connected subgraph, even when
it has no large common neighborhoods. The two kinds of tests serve
different purposes.
\begin{itemize}
\item Power sums put the possible evaluations in any low-dimensional
rational span on a bounded number of algebraic curves and isolated
points. Many neighbors on one curve force a candidate to agree with
that curve at all three tags.
\item Bilinear tests bound the dimension of the space spanned by
tensors of adjacent rows in terms of the dimension of the row span.
If agreement fails to spread, high connectivity gives many edges
leaving a curve. Their tensors violate the bound.
\end{itemize}
We give the host and the dimension bound in
Sections~\ref{sec:host} and~\ref{sec:bilinear}, then prove agreement
in Sections~\ref{sec:curves} and~\ref{sec:rank}. Section~\ref{sec:arith}
constructs the power sums independently.

In a cubic graph vertex connectivity is at most three.
Section~\ref{sec:regular} uses a different local constraint.
A vertex of a cubic copy with just three available neighbors must
use them all. We arrange for this to force a choice throughout a
connected region. Two distinct choices propagating throughout one
region would give two copies sharing a neighbor. Doubling again
would require four edges at one vertex. Figure~\ref{fig:double} shows
the first step.

\paragraph{AI disclosure.}
Radu Curticapean initiated and directed an investigation into the
parameterized complexity of detecting subgraphs. The use of polynomial
constraints to control how a pattern can embed in the host parallels
ideas from earlier AI-assisted work on approximating subgraph counts,
some of which remains unpublished. AI systems developed the mathematical
arguments, drafted the manuscript, performed computational checks and
reviewed the proofs. No claim of authorship or priority is made.

\input{graph}
\input{host}
\input{bilinear}
\input{curves}
\input{rank}
\input{arithmetic}
\input{regular}
\input{end}
\end{document}

%% file: graph.tex
\section{Placing the clique constraints}\label{sec:graph}

This section reduces the theorem to a construction for highly
connected graphs. A graph is $K$-connected if it has more than $K$
vertices and stays connected after deleting any set of fewer than
$K$ vertices. All connectivity in the paper is vertex connectivity.

\subsection{The required guarantee}

We call the vertices of $H$ \emph{positions}. A graph over $H$ is
a graph $X$ equipped with a homomorphism $\pi:X\to H$. A
\emph{section} chooses one vertex over each position, preserving
all edges of $H$. Thus it is a particular kind of embedding.
For each position $x$ prescribe a set $P_x\subseteq[k]$ of two roles.
Each vertex $v$ over $x$ specifies a vertex $a_i(v)$ of $G$ for each
$i\in P_x$. These two input vertices must form an edge of $G$.

\begin{lemma}[Agreement on connected subgraphs]\label{lem:agreement}
There is a computable $K=K(k)$, for $k\ge3$, with the following
property. For any $H$, assignment of the sets $P_x$, and input $G$,
we can construct a list of graphs over $H$ as above in deterministic
time $f(k,h)(n+1)^{O(1)}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $K_k\into G$, some graph in the list has a section.
\item In every graph in the list, let $J$ be any $K$-connected subgraph
on at most $h$ vertices. Then $\pi$ is injective on $V(J)$ and
\[
  a_i(v)=a_i(w)
  \qquad\bigl(v,w\in V(J),\ i\in P_{\pi(v)}\cap P_{\pi(w)}\bigr).
\]
\end{enumerate}
\end{lemma}

The threshold is fixed before $H$ is known. The conclusion in (ii)
applies to arbitrary subgraphs, even when the roles, positions and
projection are hidden from the embedding algorithm.

\subsection{Covering all maximum images}

Write $\ell=\binom{k}{2}$. The following observation lets us assign
roles without predicting where a given copy will land.

\begin{lemma}\label{lem:cover}
Let $a$ be the maximum order of an induced $K$-connected subgraph of
$H$, and suppose $a\ge 2(K-1)+\ell$. One can assign the pairs $P_x$
so that every induced $K$-connected subgraph of order $a$ contains
every pair of roles.
\end{lemma}

\begin{proof}
Let $\AAset$ consist of the vertex sets of these maximum subgraphs.
For any $p\ge1$ distinct members we claim
\begin{equation}\label{eq:overlap}
             pa-\left|\bigcup_{\nu=1}^p A_\nu\right|
                     \le (p-1)(K-1).
\end{equation}
For $p=1$ the left side is zero. For $p>1$ the union has more than $a$
vertices. Its induced graph therefore has a separator of size less than
$K$, possibly empty, leaving at least two components. Each $A_\nu$
survives nonempty and connected. Split the family into two nonempty
parts according to the surviving components. Their unions intersect
only in the separator. Applying induction to the parts costs at most
$(p-2)(K-1)$ and the intersection costs at most $K-1$ more.

Within this subfamily, a position used $j\ge2$ times contributes $j-1$
to the left side of~\eqref{eq:overlap}. Since $j\le 2(j-1)$, the
number of incidences at shared positions is at most $2(p-1)(K-1)$.
Some member thus has at least $\ell$ positions belonging to no other
member of the subfamily. Remove it, assign pairs recursively to the
remaining union, and use its private positions for the $\ell$ pairs.
The empty family needs no assignments. Give all unassigned positions
any pair.
\end{proof}

\subsection{From average degree to one instance}

The only density result needed is Mader's theorem~\cite{mader}.
We include the short argument in the form used here, following
Diestel~\cite[Theorem~1.4.3]{diestel}.

\Needspace{13\baselineskip}
\begin{lemma}\label{lem:mader}
If $s\ge1$ is an integer and $H$ contains a subgraph of average degree
at least $4s$, then $H$ contains an induced $s$-connected subgraph.
\end{lemma}

\begin{proof}
Choose an induced subgraph of minimum order $u\ge 2s+1$ having more
than $2s(u-s)$ edges. The vertex set of the given subgraph qualifies.
The complete graph bound excludes $u=2s+1$. Deleting one vertex shows
that the minimum degree exceeds $2s$. If a separator of order $z<s$
splits the graph, take the graphs on the two nonempty sides, each
including the separator. By the degree bound both orders are at least
$2s+1$. They sum to $u+z$. By minimality their edge counts sum to at
most $2s(u+z-2s)$, too few to cover all edges.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:point} from Lemma~\ref{lem:agreement}]
Set $s=2K+\ell$ and $\beta(k)=4s$. Lemma~\ref{lem:mader} gives a
$K$-connected induced subgraph of order at least $s+1$. Thus
Lemma~\ref{lem:cover} applies. We can make all choices by exhaustive
search on $H$. With these pairs, take the disjoint union $X$ of the
graphs in Lemma~\ref{lem:agreement}, forgetting the projections.
A clique gives a section in one summand and hence $H\into X$.

Conversely, fix an embedding of $H$ in $X$. Choose one maximum set
$A$ in the source as in Lemma~\ref{lem:cover}. Its image $J$ is connected, hence lies
in one summand even when $H$ is disconnected. By agreement, $\pi$
maps $J$ injectively onto a set $A'$ of $a$ positions. The graph
$H[A']$ contains a spanning copy of $H[A]$, so it is $K$-connected.
Consequently $A'$ is also a maximum set and all role pairs occur there.
Agreement on $J$ supplies one input vertex per role. Each pair is
adjacent in $G$, so these vertices are also distinct. They form a
$k$-clique. The projections are used only in this argument, and
the single output instance has exactly the prescribed pattern.
\end{proof}

%% file: host.tex
\section{Encoding a clique by three evaluations per position}\label{sec:host}

We now prove Lemma~\ref{lem:agreement}. The degree of the polynomial
encoding a clique grows with $k$. Guessing that polynomial outright
would cost about $n^k$ choices. We will enumerate only certain scalar
polynomials derived from it. Their combined coefficient count,
weighted by the number of bits per coefficient, is small enough for a
fixed-parameter reduction.

\subsection{The two tests}\label{sec:inputs}

A rational subspace of $\C^m$ means a complex linear subspace spanned
by rational vectors. When the span of integer rows is taken over $\C$,
it is automatically rational. We state here the arithmetic property
we need and defer its proof to Section~\ref{sec:arith}.

\begin{lemma}[Power sums on rational subspaces]\label{lem:forms}
Given a positive integer $a$ and a positive rational $\eta$, we can
compute integers $m_0,e_\ast,T\ge1$ with the following property.
For every positive multiple $m$ of $m_0$ we can construct homogeneous
forms $F_i\in\Z[X_1,\ldots,X_m]$ of positive degrees $e_i\le e_\ast$
such that
\begin{equation}\label{eq:budget}
                       \sum_i e_i^3\le\eta m.
\end{equation}
On any rational subspace of dimension at most $a$, every joint fiber
of the forms has at most $T$ complex points. The joint zero fiber on
that subspace is $\{0\}$.
\end{lemma}

The number of forms may grow with $m$. We need the bound $T$
before choosing $H$. For the rest of the proof put
\[
  d=k-1,\qquad L=100 k^2,\qquad D=12L,\qquad \dt=4LD.
\]
Use Lemma~\ref{lem:forms} with $a=\dt$ and $\eta=1/L$.
The threshold $K$ will depend only on $k,e_\ast,T$. The pattern can
now be given. Take $m\ge\max\{1,3h\}$ to be the smallest multiple of
both $m_0$ and $L$ in this range, and put $r=m/L$.

The second test uses $r$ integer bilinear forms
$\Gamma_1,\ldots,\Gamma_r$ on $m$ coordinates. It will control the
span of outer products of rows at adjacent vertices. To describe
the construction we may use any distinct integer tags $t_x>k$ for
the positions and any such bilinear forms. We specify the choices in
Lemmas~\ref{lem:bilinear} and~\ref{lem:tags}. The tags are chosen
first and the bilinear forms second. Both choices are computable from
$k,H$ alone.

\subsection{From a clique to a list of graphs}

Assume $n\ge1$, as we can output an empty list for the empty input
graph. Compute $N=\lceil n^{1/m}\rceil$ by integer comparisons.
Assign distinct vectors
$v(a)\in[ N ]^m$ to the vertices $a$ of $G$. Use
$\widehat v(a)=d!\,v(a)$ as the encoding of $a$.
For an ordered clique $a_1,\ldots,a_k$ let $Y$ be the vector polynomial
of degree at most $d$ interpolating
\[
                     Y(i)=\widehat v(a_i)\qquad (i\in[k]).
\]
Its coefficients are integers. The denominator of the $i$th
Lagrange basis polynomial has absolute value $(i-1)!(k-i)!$, which
divides $d!$. Each coefficient in each coordinate is bounded by
$c_k N$ in absolute value. At a position tag the entries of $Y(t_x)$
are bounded by $c_{k,H}N$. Here and below constants with these
subscripts are computable, may increase at each use, and are
independent of $n$.

In the intended copy the candidate over $x$ with roles $p<q$ has the
three \emph{tagged rows}
\[
                   (t_x,Y(t_x)),\qquad (p,Y(p)),\qquad (q,Y(q)).
\]
The first is its main row. By a row we mean the vector alone when
taking linear spans. Only the two role rows must encode input
vertices. For example, for $k=3$ we have
$Y(4)=Y(1)-3Y(2)+3Y(3)$. A position with tag $4$ and roles $1,2$
carries the first two clique vertices explicitly, while its main row
also depends on the third vertex.

\paragraph{Trials.}
Make one graph per simultaneous guess of the integer coefficients of
the scalar polynomials given by
\begin{equation}\label{eq:guess}
 \begin{aligned}
    f_i(t)&=F_i(Y(t)),&
    g_i(t,s)&=F_i(Y(t)-Y(s)),\\
    Q_j(t,s)&=\Gamma_j(Y(t),Y(s)) &&(1\le j\le r).
 \end{aligned}
\end{equation}
Use degree at most $de_i$ for $f_i$, total degree at most $de_i$
for $g_i$ and individual degrees at most $d$ for $Q_j$.
Expansion gives coefficient bounds $c_{k,H}N^{e_i}$ for $f_i,g_i$
and $c_{k,H}N^2$ for $Q_j$. Enumerate the entire boxes of coefficients
and require $g_i(t,t)=0$ identically. A surviving guess need not come
from any polynomial $Y$.

\paragraph{Candidates.}
For each position $x$ with roles $p<q$ and each ordered edge $(a,b)$
of $G$ use one candidate per tuple
\[
               (t_x,u),\qquad(p,\widehat v(a)),\qquad(q,\widehat v(b)),
\]
where $u$ is an integer vector in the box for $Y(t_x)$.
Keep it if every tagged row $(t,w)$ satisfies
\begin{equation}\label{eq:unary}
                            F_i(w)=f_i(t)\qquad\text{for all }i.
\end{equation}
This candidate assigns $a$ to role $p$ and $b$ to role $q$.

\paragraph{Edges.}
Join candidates only over adjacent positions of $H$. Require for
every choice of one tagged row from each candidate, in both orders
$(t,w),(s,w')$, that
\begin{equation}\label{eq:cross}
    F_i(w-w')=g_i(t,s)\quad\text{for all }i,\qquad
    \Gamma_j(w,w')=Q_j(t,s)\quad\text{for all }j.
\end{equation}
These conditions define an undirected graph. For a clique the guess
in~\eqref{eq:guess} occurs, and using the three actual evaluations
at every position gives a section. This proves part (i) of
Lemma~\ref{lem:agreement}.

To see the effect of the tests, suppose two adjacent candidates
share a role. Their vectors at this role have difference $w-w'$
annihilated by every $F_i$, since $g_i(t,t)=0$. Applying
Lemma~\ref{lem:forms} on the rational span of the difference gives
$w=w'$. The difficulty is that the vertices mentioning this role may
be far apart. Section~\ref{sec:curves} will use the varying position
tags to make the same comparison at a distance.

\subsection{Cost of enumeration}\label{sec:cost}

The factor $e_i^3$ in~\eqref{eq:budget} pays both for bivariate
interpolation and for the height of the coefficients.
Each of $f_i,g_i$ has at most $(de_i+1)^2\le k^2e_i^2$ coefficient
slots. Each $Q_j$ has $k^2$ slots. The number of trials is at most
\[
 c_{k,H}N^{\,2k^2\sum_i e_i^3+2rk^2}
       \le c_{k,H}N^{4k^2m/L}\le c_{k,H}N^m .
\]
There are at most $c_{k,H}N^{3m}$ candidates per trial.
Since $N^m\le 2^m n$, even testing every pair in each trial takes
only $f(k,h)(n+1)^{O(1)}$ time. Indeed the number of arithmetic
operations per test is parameter-bounded, on integers of bit length
at most $c_{k,H}(1+\log(n+1))$. All parameter-only costs can be
bounded in terms of $k,h$ by maximizing over the finitely many
patterns and assignments of this size.

%% file: bilinear.tex
\section{Bounding the span of edge tensors}\label{sec:bilinear}

For vectors $w,w'\in\C^m$ we write $w\otimes w'$ for the array
$(w_iw'_j)_{i,j}$. A bilinear form acts as a linear functional on
these arrays. The dimension of a span of arrays counts independent
equations imposed on each form. This gives a way to control whole
configurations of candidates using only pairwise tests.

\begin{lemma}\label{lem:bilinear}
For the fixed tags, $m$ and $r$ in Section~\ref{sec:host}, one can
compute integer bilinear forms $\Gamma_1,\ldots,\Gamma_r$ as follows.
Take any list of at most $3h$ tagged rows $(z_i,w_i)$ with tags
among the position and role tags, vectors in $\C^m$, and any set
$\mathcal P$ of ordered pairs of indices. Suppose that for each $j$
there is a polynomial $Q_j$ of individual degrees at most $d$ with
\[
           \Gamma_j(w_i,w_{i'})=Q_j(z_i,z_{i'})
                          \qquad ((i,i')\in\mathcal P).
\]
Write $R$ for the dimension of the span of the rows and $E$ for
the dimension of the span of $w_i\otimes w_{i'}$ over $\mathcal P$.
Then
\begin{equation}\label{eq:tensor}
                           E\le 2LR+k^2 .
\end{equation}
The same forms work for all such choices.
\end{lemma}

\begin{proof}
Regard the $rm^2$ entries of the matrices of the forms as variable.
For fixed $R,E$ violating~\eqref{eq:tensor}, we describe all bad
matrix tuples by finitely many rational maps over $\Q$. Fix the
discrete choices of indices, tags and pairs. Choose $R$ of the rows
as a basis. Specifying their entries and expressing the rows in this
basis uses at most $mR+3hR$ scalars. Allow $rk^2$ scalars for the
coefficients of the $Q_j$.

For a fixed $j$, the coefficient matrix of the equations in the $m^2$
entries of $\Gamma_j$ has rows $w_i\otimes w_{i'}$, hence rank $E$.
Choose a nonsingular $E$ by $E$ minor. The same choice works for all
$j$. Give the remaining $m^2-E$ entries per form as free parameters
and solve for the pivot entries by Cramer's rule. This uses at most
\[
               mR+3hR+rk^2+r(m^2-E)<rm^2
\]
parameters in all, since $3h\le m$, $r=m/L$ and $E>2LR+k^2$.
The formulas need only cover the bad tuples. We may ignore unused
equations and discard choices whose minor vanishes identically.

For clarity, $q$ rational functions of fewer than $q$ variables satisfy
a computable nonzero polynomial relation over $\Q$. Take monomials
in the functions up to total degree $u$ and multiply by the $u$th
power of a common denominator. There are $\binom{u+q}{q}$ such
monomials. The resulting polynomials have degree $O(u)$ in fewer
than $q$ variables, so for large $u$ they are linearly dependent.
Increasing $u$ and solving rational linear systems finds a relation.
It holds wherever the chosen denominator is nonzero.

Multiply one such relation for each rational map over all discrete
choices and violating ranks. The resulting nonzero polynomial in the
matrix entries vanishes on every bad tuple. A nonzero polynomial
cannot vanish on the entire integer lattice, by induction on the
number of variables. Search for an integer tuple avoiding its zero
set. This computation uses only the parameters.
\end{proof}

For a subgraph $J$ as in Lemma~\ref{lem:agreement}, take its three
rows per vertex and both orientations of every pair of rows across
each edge. The bilinear part of~\eqref{eq:cross} gives exactly the
hypothesis of Lemma~\ref{lem:bilinear}. In Section~\ref{sec:rank}
we will contradict~\eqref{eq:tensor} if agreement fails.

%% file: curves.tex
\Needspace{9\baselineskip}
\section{How a curve determines a choice}\label{sec:curves}

Fix any trial, including one whose guesses do not arise from
interpolation. We explain why the power sums in~\eqref{eq:unary}
and~\eqref{eq:cross} enforce agreement. The main rows have many
possible tags, whereas each role has a single tag. An identity on a
curve of main rows lets us specialize the varying tag to any role.

\subsection{Degree bounds and the choice of tags}\label{sec:degree}

We use elementary facts about varieties over $\C$.
The degree of an irreducible affine variety is that of its projective
closure. We bound the sum of degrees of all irreducible components,
including the isolated points. The projective dimension theorem and
the hypersurface case of B\'ezout's theorem give the following rules
\cite[Chapter~I, Theorems~7.2 and~7.7]{hartshorne} and
\cite[Propositions~A.24--A.25, A.32 and Theorem~A.34]{dgw}.
A projective variety of positive dimension meets every hyperplane.
Cutting an irreducible variety of degree $\delta$ by a hypersurface of
degree $P$ that does not contain it gives components of dimension one
less, with sum of degrees at most $P\delta$, or gives the empty set.
For the affine case apply the projective bound and discard components
at infinity.

In particular, polynomials of degrees at most $P\ge1$ in $u$ variables
have a common zero set of total component degree at most $P^u$,
independently of their number. Give each component $Z$ weight
$\deg(Z)P^{\dim Z}$. Starting with the entire space, each new equation
either leaves $Z$ intact or replaces it by components of total weight
at most its old weight. Removing redundant components only decreases
the sum. We will also use this argument on a projective linear space.

For the constants of Section~\ref{sec:inputs}, set
\begin{equation}\label{eq:degrees}
     P=\max\{2,de_\ast\},\qquad B=P^{2\dt+3},
     \qquad b=2B,\qquad M=\binom{b+2}{2}.
\end{equation}
We choose the position tags to distinguish polynomial identities from
accidental coincidences on a matching.

\begin{lemma}\label{lem:tags}
One can effectively choose distinct integers $t_x>k$ such that for any
$M$ ordered pairs $(x_i,y_i)$ of positions with all $2M$ positions
distinct, no nonzero polynomial in two variables of total degree at
most $b$ vanishes at all $(t_{x_i},t_{y_i})$.
\end{lemma}

\begin{proof}
For each such list take the determinant of the evaluation matrix on
the $M$ monomials. It is a nonzero polynomial in the tags. Indeed one
can build $M$ independent evaluations one by one, each time choosing
a point where a nonzero polynomial annihilated by all previous
evaluations does not vanish. The variables for all coordinates of
the $M$ points are distinct. Multiply these determinants and all
pairwise tag differences. Search the integer grid above $k$ for a
point where the product is nonzero. The same argument works if the
determinant list is empty.
\end{proof}

\subsection{Low-dimensional spans}\label{sec:spans}

Let $S\subseteq\C^m$ be a rational subspace of dimension at most
$\dt$. Inside $\C\times S$ consider the set
\[
 V(S)=\{(t,u): F_i(u)=f_i(t)\text{ for every }i\}.
\]
It has total component degree at most $P^{\dt+1}\le B$, in linear
coordinates on $S$. At any fixed tag, at most $T$ vectors in $S$ pass
all the equations by Lemma~\ref{lem:forms}. Thus at each position
there are at most $T^3$ candidates with all three rows in $S$.
Here we use the fact that a tuple specifies only one candidate at
its position.

\begin{lemma}\label{lem:surjective}
Each irreducible component of $V(S)$ is an isolated point or a curve.
Every curve component $C$ contains a point above every complex tag $z$.
\end{lemma}

\begin{proof}
A component with constant tag is a point by the finite fiber bound.
On any other component a hyperplane fixing the tag through one of
its points cuts the dimension by one and leaves a finite nonempty
set. The component is therefore a curve.

Keep $t$ affine and take the projective closure only in the vector
coordinates, in $\mathbb A^1\times\PP^{\dim S}$. With homogeneous
vector coordinates $[w:u]$ the closure of $C$ satisfies
\[
                        F_i(u)=w^{e_i}f_i(t).
\]
There are no points at $w=0$, since the joint zero fiber on $S$ is
$\{0\}$. Thus $C$ itself is closed in this product. Projection from a
product with projective space is closed~\cite{proper}. Its image in
the affine line is infinite and closed, hence the whole line.
\end{proof}

From now on take $\dim S\le D$ and a curve component $C$ of $V(S)$.
Call a tagged row $(z,w)$ \emph{compatible with $C$} if
\begin{equation}\label{eq:compat}
           F_i(u-w)=g_i(t,z)\qquad
                  \text{for all }(t,u)\in C\text{ and all }i.
\end{equation}
A candidate is compatible if each of its three rows is compatible.
The distinction between passing a test on finitely many edges and
satisfying this identity is important.

Fix a subgraph $J$ of a trial graph. Write $I=I(C,S)$ for the set
of its vertices whose three rows are in $S$ and whose main tagged row
lies on $C$. Set $A=BT^3$.

\begin{lemma}[Forcing a row]\label{lem:force}
A compatible tagged row $(z,w)$ of a candidate satisfies
$C\cap(\{z\}\times S)=\{(z,w)\}$. In particular every compatible
vertex of $J$ lies in $I$. Every vertex of $J$ with more than $A$
neighbors in $I$ is compatible.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:surjective} there exists $(z,u)\in C$.
For any such point,~\eqref{eq:compat} gives
$F_i(u-w)=g_i(z,z)=0$ for all $i$. Although $u$ may be complex,
the candidate row $w$ is integral. Hence $S+\C w$ is rational and
has dimension at most $D+1\le\dt$. The zero fiber property gives
$u=w$. Applying this to all three rows proves the assertion about $I$.

If a candidate row fails an identity in~\eqref{eq:compat}, that
equation holds at at most $P\deg C\le B$ points of $C$. By
\eqref{eq:cross} all main rows of its neighbors in $I$ give such
points. Each point fixes the position by its tag and accounts for at
most $T^3$ candidates in $I$. Hence this vertex has at most $A$
neighbors there.
\end{proof}

If $I=V(J)$ and $J$ has minimum degree greater than $A$, this proves
agreement. Every tag used in $J$ has a unique row. In particular two
vertices above the same position would have identical triples, and
two occurrences of a role encode the same input vertex.

\subsection{A matching leaving a curve}\label{sec:matching}

We now bound the cost in dimension of having many independent edges
leave $I$. A matching in $J$ may project to edges with common endpoints.
The bound on candidates per position will let us extract distinct
tags before using Lemma~\ref{lem:tags}.

\begin{lemma}\label{lem:matching}
Set $W=4T^3M B\ell T^2$. If a matching of $W$ edges in $J$ runs
from $I$ to its complement, then the rows of its endpoints outside
$I$ span a space of dimension greater than $\dt$.
\end{lemma}

\begin{proof}
Orient the edges from sources in $I$ to targets outside $I$.
Suppose the target rows span $S'$ of dimension at most $\dt$.
This space is rational. Each position is used at most $T^3$ times
at sources and at most $T^3$ times at targets. The two positions of
an edge are distinct. Keeping an edge and discarding all edges incident
to either of its positions thus costs at most $4T^3$ edges including
the one kept. We retain at least $M B\ell T^2$ edges using pairwise
distinct positions.

Group the retained targets by a component of $V(S')$ containing
their main row (choose one if necessary), by their pair of roles and
by both role vectors. There are at most $B\ell T^2$ groups, since a
given role fixes its tag and there are at most $T$ choices in $S'$
at that tag. Select $M$ edges from one group. Its common component
$C'$ is a curve as the main tags are distinct.

Write $(t,u)\in C$ and $(s,u')\in C'$. Consider the equations
\begin{align*}
                  F_i(u-u') &= g_i(t,s),\\
                  F_i(u-w) &= g_i(t,z)
                 &&\text{for each of the two fixed target role rows }(z,w).
\end{align*}
By the tests on the selected edges all these equations hold at the
$M$ corresponding points of $C\times C'$. We claim that every equation
is an identity on that product.

Indeed, the product is an irreducible surface and is a component of
$V(S)\times V(S')$ over $\C$. The latter set is defined by polynomials
of degrees at most $P$ in at most $2\dt+2$ variables, using linear
coordinates in each subspace. If one equation is not an identity
on the surface, its zero set there has dimension at most one and total
component degree at most $P^{2\dt+3}=B$.

There is a nonzero polynomial in $t,s$ of total degree at most $b$
vanishing on this entire zero set. To see this, on each curve
component of degree $\delta$ impose vanishing at $b\delta+1$ distinct
points of the component. These conditions force vanishing on the
curve by the degree bound, even if some of their tag pairs coincide.
Impose one further condition per isolated point. There are at most
$(b+1)B<M$ homogeneous linear conditions on $M$ coefficients.
Such a polynomial would vanish at the $M$ selected tag pairs, contrary
to Lemma~\ref{lem:tags}.

Thus the identities hold. Substituting any of the selected target
points on $C'$ shows that all three of its rows are compatible with
$C$. By Lemma~\ref{lem:force} that target belongs to $I$, a
contradiction.
\end{proof}

%% file: rank.tex
\section{Agreement from vertex connectivity}\label{sec:rank}

We finish the proof of Lemma~\ref{lem:agreement} assuming only the
arithmetic lemma. Choose, for example,
\[
                  K= B(2A+2W+2).
\]
Here $B,A,W$ come from~\eqref{eq:degrees} and
Lemmas~\ref{lem:force} and~\ref{lem:matching}. In particular
$K/B>A+2W$ and $K$ is independent of $h,m$ and $n$.
Fix a $K$-connected $J$ on at most $h$ vertices in any trial.
Its minimum degree is at least $K$.

Let $\UU$ be the span of all its rows and let $\EE$ be the span of
$w\otimes w'$ for rows at the ends of each edge of $J$, in both
orders. Put $R=\dim\UU$ and $E=\dim\EE$. Since role vectors have
positive entries, $R\ge1$. Suppose no set $I(C,S)$ with $\dim S\le D$
contains all vertices of $J$. We will show that $E>4LR$, contradicting
$E\le 2LR+k^2$ from Lemma~\ref{lem:bilinear}.

\subsection{Counting new dimensions}

We build $\UU$ from zero by adjoining subspaces. To count only
contributions that are new at each step, define for $U\subseteq\UU$
\[
                e(U)=\dim\bigl(\EE\cap(U\otimes\C^m)\bigr).
\]
Suppose a step enlarges $U$ to $U^+$. Take any list of oriented
edges for which we have selected one row in $U^+\setminus U$ at
each first endpoint. Then
\begin{equation}\label{eq:increment}
 e(U^+)-e(U)\ \ge\
 \dim\Span\{\text{all rows at the corresponding second endpoints}\}.
\end{equation}
Indeed, choose a linear functional $\lambda$ zero on $U$ and nonzero
on every selected first row. Finitely many proper hyperplanes cannot
cover the dual of the quotient. The map
$w\otimes w'\mapsto\lambda(w)w'$ kills the old intersection and maps
the new one onto a space containing all indicated second rows.
A second row used in an earlier step can therefore contribute again.

\subsection{Two ways to enlarge the span}

Given $U\ne\UU$, take a vertex $v$ with some row outside $U$.
Let $S$ be the span of all three rows at all neighbors of $v$ in $J$.
We will increase $e(U)$ by more than $4L$ times the increase in
$\dim U$.

\paragraph{Large neighbor span.}
If $\dim S>D$, adjoin the three rows of $v$. Applying
\eqref{eq:increment} to all edges out of $v$ gives an increase
greater than $D=12L$, and the dimension increases by at most three.

\paragraph{Small neighbor span.}
Suppose $\dim S\le D$. The main rows of the neighbors lie in
$V(S)$, which has at most $B$ components. Some component accounts for
at least $K/B$ neighbors. It cannot be an isolated point, which would
account for at most $T^3$. Thus there is a curve $C$ with
$|I(C,S)\cap N_J(v)|\ge K/B>A$. Write $I=I(C,S)$.
Lemma~\ref{lem:force} makes $v$ compatible. All its tagged rows lie
on $C$, including a row whose vector is outside $U$.

Consequently $U^+=U+S$ has dimension larger than $\dim U$ by
between one and $D$. Also, at most $A$ vertices in $I$ have their
main vectors in $U$. Indeed a linear form vanishing on $U$ and
nonzero on the row just found cuts $C$ in at most $\deg C\le B$
points. Each point accounts for at most $T^3$ vertices.

Every vertex outside $I$ has at most $A$ neighbors in $I$, again by
Lemma~\ref{lem:force}. Thus the nonempty complement has size at least
$K-A+1$. There is a matching of $W$ edges from $I$ to its complement
avoiding the exceptional vertices of $I$ whose main vectors lie in
$U$. Otherwise delete these exceptional vertices and both ends of a
maximal matching across the remaining cut. This deletes at most
$A+2(W-1)<K$ vertices. Both sides survive since $|I|\ge K/B$ and
$|V(J)\setminus I|\ge K-A+1$. There is no surviving crossing edge,
contrary to $K$-connectivity.

Use the main vectors at the inside ends of the matching in
\eqref{eq:increment}. They belong to $U^+\setminus U$.
Lemma~\ref{lem:matching} gives an increase greater than $\dt=4LD$,
as required.

\paragraph{Conclusion.}
In either case we make strict progress. Summing from zero to $\UU$
gives $E=e(\UU)>4LR$, the desired contradiction. Hence some
$I(C,S)$ is the whole vertex set. The observation following
Lemma~\ref{lem:force} proves both injectivity and role agreement.
Together with Section~\ref{sec:host} this proves
Lemma~\ref{lem:agreement} once Lemma~\ref{lem:forms} is established.

%% file: arithmetic.tex
\section{Power sums on rational subspaces}\label{sec:arith}

We prove Lemma~\ref{lem:forms}. The geometric aim is related to
the everywhere-finite varieties of Dvir and Lovett
\cite[Theorem~2.4 in the preprint]{dl}. We need bounded intersections
for every fiber, with an arbitrarily small budget for the sum of
cubed degrees. We can restrict the subspaces to those defined over
$\Q$, even though we count all complex points. This distinction is
essential. When $\eta<1$ there are fewer than $m$ forms. By projective
dimension they have a nonzero common complex zero. The complex line
it spans would already violate the conclusion if we allowed every
complex subspace of dimension one.

The arithmetic step is related to the use of power sums in the
$p$-adic counterexamples of Lewis and Montgomery~\cite{lm} and in
Wooley's construction of diagonal systems~\cite[Theorem~1.2]{wooley}.
We give the argument for the uniformity needed here. First exclude
solutions in number fields of bounded degree with a small cost per
coordinate. Then repeat at several degree bounds to exclude all
projective solutions on each rational subspace.

\subsection{Excluding points of bounded degree}\label{sec:block}

For a positive integer $E$ put
\[
           Q=\operatorname{lcm}_{1\le f\le E}(2^f-1).
\]
Choose an integer $v>2E$ and let $n_0=2^{\lfloor(v-1)/E\rfloor}$.
On a block of $n_0$ coordinates take the forms
\begin{equation}\label{eq:powers}
                \sum_{\nu=1}^{n_0}X_\nu^{Qj},
                           \qquad v\le j\le 2v-1 .
\end{equation}

\begin{lemma}\label{lem:block}
Over every number field of degree at most $E$, the only common zero
of~\eqref{eq:powers} is zero. For fixed $E$ the sum of the cubed
degrees divided by $n_0$ tends effectively to zero as $v$ increases.
\end{lemma}

\begin{proof}
Suppose $x$ is a nonzero solution. Take a prime above $2$ in its
number field, and use the discrete valuation normalized to have
value group $\Z$. Let $\mathfrak p$ be the maximal ideal of the
valuation ring. The valuation of $2$ is a positive integer $e\le E$
and the residue field has order $2^f$ for some $f\le E$
\cite[Theorem~3.34]{milne}. Divide the coordinates by one of smallest
finite valuation. All coordinates are now integral at the prime and
at least one is a unit. The equations are unchanged by this scaling.

Each $t_\nu=x_\nu^Q$ reduces to $1$ for a unit and to $0$ otherwise.
The polynomial
\[
          g(t)=\sum_{j=v}^{2v-1}\binom{2v-1}{j}
                         t^j(1-t)^{2v-1-j}
\]
is divisible by $t^v$, and $1-g(t)$ is divisible by $(1-t)^v$
by the complementary terms of the binomial expansion of $1$.
Thus $g(t_\nu)$ detects a unit even modulo $\mathfrak p^v$.
But $g$ involves only powers $v$ through $2v-1$. Taking the integer
linear combination of~\eqref{eq:powers} with the coefficients of $g$
gives
\[
       0=\sum_\nu g(t_\nu)
         \equiv \#\{\nu:x_\nu\text{ is a unit}\}\pmod{\mathfrak p^v}.
\]
This count is between $1$ and $n_0$. Its valuation is at most
$e\log_2 n_0\le v-1$, a contradiction. Finally, the cost per
coordinate is bounded by
\[
              v(2Qv)^3\big/2^{\lfloor(v-1)/E\rfloor},
\]
which proves the second assertion.
\end{proof}

\subsection{From number fields to complex fibers}\label{sec:lift}

The degree bound on the number fields can increase between levels.
The point is that the bound at the next level depends only on the
degrees already chosen and the dimension limit $a$.

\begin{lemma}\label{lem:point}
Suppose a projective algebraic set defined over $\Q$ has sum of
component degrees at most $E$. Each geometric irreducible component
contains a point defined over a number field of degree at most $E$.
\end{lemma}

\begin{proof}
Work over $\overline{\Q}$. The components remain irreducible over
$\C$, since the base field is algebraically closed~\cite{base}.
For a component of dimension $j$ cut all components of dimension $j$
by $j$ sufficiently general rational hyperplanes. At each step choose
a hyperplane containing none of the finitely many current components
of these cuts. Such rational choices exist since rational tuples are
Zariski dense. The projective intersection bound shows that the
result consists of at most $E$ points and meets every original
component of dimension $j$. For $j=0$ use the points themselves.
This finite set is invariant under the absolute Galois group, which
permutes the original components of each dimension. Normalize a
nonzero coordinate of a point to one. The field generated by its
coordinates has degree equal to its orbit size, at most $E$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:forms}]
Construct $a$ levels. Start with $P_0=1$. At level $i$ use
Lemma~\ref{lem:block} with $E=P_{i-1}^{a}$ and choose $v$ large
enough that the cost per coordinate is at most $\eta/a$. Let $n_i$
be this block size and $P_i$ the largest degree so far, including
$P_0$. These numbers are chosen without knowing $m$.
Take $m_0$ to be a common multiple of the $n_i$. In every dimension
$m$ divisible by $m_0$, partition the coordinates at level $i$ into
blocks of size $n_i$, and take the forms of~\eqref{eq:powers}
on every block. Use all levels. This gives~\eqref{eq:budget} with
$e_\ast=P_a$.

Let $S$ be a rational subspace of dimension $j$ with $1\le j\le a$.
Choose a rational basis and start with its projectivization
$\PP^{j-1}$. Before level $i$, the common zero set of all previous
forms there is defined over $\Q$ and has total component degree at
most $P_{i-1}^{j-1}$ by Section~\ref{sec:degree}.
By Lemma~\ref{lem:point} each component contains a point defined
over a field of degree at most $P_{i-1}^a$. At that point some block
of level $i$ has a nonzero coordinate. The ambient coordinates are in
the same number field because the basis is rational. By
Lemma~\ref{lem:block} at least one new equation fails at the point.
Thus each surviving component is cut properly by at least one new
equation. The maximum dimension drops by at least one whenever the
set is nonempty. After $j$ levels the projective zero set is empty.

For arbitrary complex constants $c_i$, homogenize $F_i(u)=c_i$ on
$S$ to $F_i(u)=c_i w^{e_i}$ in $\PP^j$, now indexing the individual
forms. At $w=0$ there is no solution by the preceding argument.
Every positive-dimensional projective variety meets this hyperplane,
so the intersection is finite. Its size is at most $P_a^j$ by the
degree bound. We may take $T=P_a^a$, which covers also $j=0$.
This proves the lemma.
\end{proof}

%% file: regular.tex
\section{The dichotomy for regular patterns}\label{sec:regular}

We now prove Theorem~\ref{thm:regular}. For each clique size $k$
we can already handle every regular component of degree at least
$\beta(k)$ by Theorem~\ref{thm:point}. This leaves finitely many
degrees. For these, treewidth supplies connected regions in which a
single local choice must propagate. The proof below adapts
Sections~2--3 of the earlier note~\cite{regular}. In its doubling step
we need only count the neighbors of one vertex at a time.

\subsection{Treewidth and components}\label{sec:components}

We recall the algorithm for the easy direction and explain how to
use just one component in a hardness proof. Both arguments apply
without regularity.

A tree decomposition of a graph assigns a bag of vertices to each
node of a tree. The bags containing each vertex must form a nonempty
subtree, and some bag must contain both ends of each edge. The least
possible maximum bag size minus one is the \emph{treewidth} $\tw$,
taken to be zero for the empty graph. Restricting bags to one
component and, conversely, joining decomposition trees by arbitrary
edges proves the maximum rule for nonempty disjoint unions.

\paragraph{Bounded treewidth.}
Here is the color-coding argument~\cite{detect-ayz}. For a pattern
of order $h\ge1$ and treewidth $w$, find an optimal decomposition by
exhaustive search. It suffices to try trees with at most $2^h$ bags.
Indeed, one can contract any edge with one bag contained in the other,
retaining the larger bag. Two identical bags would force such an edge
on the path between them.

On a host of order $N\ge h$, try a family of colorings by $[h]$ that
realizes every prescribed coloring of any $h$ distinct vertices.
Number the vertices in binary. Try all sets of at most $\binom h2$
bit positions and all functions from the selected bits to $[h]$.
One distinguishing bit for each pair suffices. The number of
colorings is at most $f(h)(N+1)$ since $(1+\log(N+1))^a/(N+1)$
has a computable bound depending only on $a$.

Number the pattern vertices by $[h]$ and require each to map to its
own color. This ensures injectivity. Root the decomposition and store
at each bag the color-respecting assignments that preserve its edges
and extend over its subtree. Keep an assignment if each child has a
stored assignment agreeing on the intersection. This works since all
contacts between different child subtrees pass through the bag.
There are at most $N^{w+1}$ states per bag. Even testing all pairs of
states takes fixed-parameter time for bounded $w$. The cases $h=0$
and $N<h$ are immediate.

\paragraph{Keeping the whole pattern.}
For all graphs $P,X,J$ we have
\begin{equation}\label{eq:cancel}
        P\sqcup J\into X\sqcup J \quad\Longleftrightarrow\quad P\into X .
\end{equation}
For the forward implication identify the two copies of $J$. Starting
at each vertex of $P$, iterate the given injection as long as its
image is in $J$. These paths are disjoint and end in $X$ by injectivity
and finiteness. Adjacent starting vertices remain adjacent and reach
$X$ at the same step, since no edge joins different summands. This
gives the embedding. The reverse implication uses the identity on $J$.

\subsection{Encoding a clique on a grid}\label{sec:grid}

For a connected $r$-regular component $P$, $r\ge3$, we will construct
a graph $X$ over $P$. As in Section~\ref{sec:graph}, a section chooses
one candidate above every position of $P$ and preserves its edges.
Here our goal is to force an arbitrary copy of $P$ to use exactly
one candidate per position.

We use the grid tiling encoding of \Clique~\cite{marx-grid}.
On a $k$ by $k$ grid give site $(i,i)$ the values $(u,u)$ for
$u\in V(G)$, and each other site the ordered edges $(u,v)$ of $G$.
Horizontal neighbors must agree in the first coordinate, vertical
neighbors in the second. The diagonal equates the row and column
choices of the same index, so a solution is exactly an ordered
$k$-clique. Subdivide each grid edge once to obtain a graph $I$.
Its new nodes are \emph{relations}. A value at a relation is a
\emph{record} listing a compatible pair of values for its two sites,
in a fixed order. The record prescribes the value at each endpoint.

\Needspace{8\baselineskip}
An \emph{induced minor model} of $I$ in $P$ consists of disjoint
nonempty connected sets $C_i$, called regions, indexed by the nodes
of $I$. Two regions have an edge between them exactly when their
indices are adjacent in $I$. Given such a model, use each vertex of
$P$ as a position in the following construction of $X$.
\begin{itemize}
\item Above a position in $C_i$ put one candidate for each value of
$i$. Above every remaining position put a single vertex, a
\emph{singleton}.
\item Put edges only above edges of $P$. Allow all pairs if at least
one position is outside the regions. Within a region match equal
values. Between regions match a record to its prescribed site value.
\end{itemize}
A solution gives a section, and conversely each section gives a
solution by connectedness of the regions and the required contacts.
There are at most $n^4$ records per relation for $n=|V(G)|$. The
construction takes $f(k,|V(P)|)(n+1)^{O(1)}$ time.

\subsection{How regularity forces local choices}\label{sec:propagate}

Let $F$ consist of the vertices and edges used by an embedding of $P$
in $X$. We have $F\cong P$, even if there are additional host edges
between the used vertices. Say that a value \emph{propagates} in a
region if $F$ contains its entire copy of that region, including all
internal edges and all edges from that copy to adjacent singletons.

\begin{lemma}\label{lem:propagation}
If no region has two distinct propagating values in $F$, the grid
has a solution.
\end{lemma}

\begin{proof}
A candidate in a relation region has at most one possible neighbor
above each of the $r$ adjacent positions. A used candidate has degree
$r$ in $F$, so it must use all these edges. In particular its record
propagates by connectedness. By hypothesis at most one record is
therefore used in each relation region.

Restrict $X$ to the vertices used by $F$. Now a site candidate also
has at most one available neighbor per adjacent position, so every
used site value propagates by the same reasoning. At most one
candidate is used above each position. There are exactly $|V(P)|$
used vertices, so every position occurs once. The projection from
$F$ onto $P$ is a bijection on vertices and hence also on edges,
since $F$ and $P$ have equally many edges. Its inverse is a section.
\end{proof}

\subsection{Doubling the number of neighbors}\label{sec:double}

We choose the regions before seeing the input graph $G$. The idea
is to place a smaller grid construction inside each region. If two
values propagate, their copies of this smaller construction can be
joined through singletons. A singleton left outside the union then
has twice as many neighbors inside it.

For this section put $D=\lfloor\log_2 r\rfloor+1$, so $2^D>r$. Let $T_1=I$.
To form $T_d$ for $d>1$, attach a private copy of $T_{d-1}$ to
each node of a new outer copy of $I$. Use one bridge per attachment,
joining the node to a fixed corner of the outer grid of $T_{d-1}$. Let $M(k,r)$ be $T_D$ with $D$ new leaves attached to each
node of $T_D$. These graphs are planar. One can draw each attached
copy in a separate disk with the endpoint of its bridge on the
outer face.

\Needspace{13\baselineskip}
\begin{lemma}\label{lem:double}
If $P$ contains $M(k,r)$ as an induced minor, one can choose regions
for the construction in Section~\ref{sec:grid} so that every embedding
of $P$ in $X$ gives a solution of the grid.
\end{lemma}

\begin{proof}
For $0\le j<D$ set $d=D-j$. Seek the following data in $P$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item An induced minor model of $T_d$, with sets called bags.
\item For each bag, $d$ distinct vertices outside all bags, called
connectors. Each has at least $2^j$ neighbors in its own bag and
none in any other bag. All connectors together are distinct and
independent.
\end{enumerate}
At $j=0$ use the model of $M(k,r)$. In each leaf set take one
vertex adjacent to the corresponding bag. The induced minor condition
ensures independence and excludes contacts with other bags.

Choose the largest feasible $j$ by exhaustive search. For each
node of the outer $I$, take its bag together with all bags in its
attached copy of $T_{d-1}$, if present, as a single region. These
regions are connected and have exactly the contacts required by $I$.
All connectors are singleton positions in $X$.

Suppose two distinct values propagate in one region. Every connector
of a bag in that region now has at least $2^{j+1}$ neighbors in the
two copies of the bag in $F$. If $d=1$, this is impossible since
$j+1=D$ and every vertex of $F$ has degree $r$.

If $d>1$, consider just the bags of the attached $T_{d-1}$ in this
region. For each such bag, unite its two copies in $F$ with one of
its connectors. The result is connected because the connector meets
both copies. All required contacts between these new bags occur
already in either copy by propagation. There are no extra contacts,
since the old bags formed an induced minor model, and the connectors
are independent and meet only their own bags. Each of the remaining
$d-1$ connectors per bag has at least $2^{j+1}$ neighbors in its
new bag and none in any other new bag.

Thus $F$ contains the data for $j+1$. Transport them to $P$ through
the isomorphism $F\cong P$, contradicting maximality of $j$.
Lemma~\ref{lem:propagation} finishes the proof.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  nodepoint/.style={circle,draw=inklink,fill=white,inner sep=0pt,minimum size=4pt,line width=.7pt},
  conn/.style={rectangle,draw=black,fill=black,inner sep=0pt,minimum size=4.5pt},
  wire/.style={line width=.7pt,draw=inklink},
  lab/.style={font=\small}]
\draw[rounded corners=5pt,fill=inklink!6,draw=inklink,line width=.6pt]
  (-1,-.38) rectangle (1,.38);
\node[lab] at (0,0) {$B$};
\draw[wire] (0,1.02)--(-.68,0) (0,-1.02)--(.68,0);
\node[nodepoint] at (-.68,0) {};
\node[nodepoint] at (.68,0) {};
\node[conn,label={[lab]right:$x$}] at (0,1.02) {};
\node[conn,label={[lab]right:$y$}] at (0,-1.02) {};
\draw[->,semithick] (1.4,0)--(4.5,0) node[midway,above,lab]{two values};
\begin{scope}[xshift=7.6cm]
\draw[rounded corners=7pt,fill=inklink!6,draw=inklink,dashed]
  (-2.32,-.54) rectangle (2.32,1.31);
\foreach \x/\v in {-1.25/a,1.25/b}{
  \draw[rounded corners=5pt,fill=white,draw=inklink,line width=.6pt]
    (\x-.92,-.38) rectangle (\x+.92,.38);
  \node[lab] at (\x,0) {$B_{\v}$};
  \draw[wire] (0,1.02)--(\x-.63,0) (0,-1.02)--(\x+.63,0);
  \node[nodepoint] at (\x-.63,0) {};
  \node[nodepoint] at (\x+.63,0) {};
}
\node[conn,label={[lab]right:$x$}] at (0,1.02) {};
\node[conn,label={[lab]right:$y$}] at (0,-1.02) {};
\node[lab,anchor=west] at (2.46,.86) {new bag};
\end{scope}
\end{tikzpicture}
\caption{One step for $r=3$. The connector $x$ joins two copies of
$B$. The remaining connector $y$ has two neighbors in the new bag.
A further duplication would force four neighbors at $y$. Only the
edges used in the argument are shown.}
\label{fig:double}
\end{figure}

For example, in the cubic case $D=2$. Suppose two distinct values
propagate in one region. If we chose $j=1$, some connector would need
at least four neighbors. If we chose $j=0$, the two copies would
supply the missing data for $j=1$, as in Figure~\ref{fig:double}.

\subsection{Finding a permitted pattern}\label{sec:find}

The last step explains where treewidth enters. We use Korhonen's
grid induced minor theorem~\cite[Theorem~1]{detect-korhonen}.
For fixed $r$ and $t$, every graph of maximum degree at most $r$
and sufficiently large treewidth contains the $t$ by $t$ grid as
an induced minor.

Consequently any fixed planar graph occurs as an induced minor
under the same degree bound and sufficiently large treewidth
\cite[proof of Corollary~2]{detect-korhonen}. To see the grid step,
draw the planar graph with disjoint small disks for vertices and
thin disjoint strips for edges outside the disks. A fine enough
square grid supplies connected sets inside the disks and paths along
the strips, giving an ordinary minor model. A still finer grid contains
the grid with each edge subdivided once as an induced subgraph, by
keeping the even rows and even columns. Delete unused vertices and
the midpoints of unused edges. Contracting the remaining edge paths
and branch sets gives the claimed induced minor.

\begin{proof}[Proof of Theorem~\ref{thm:regular}(ii)]
Given $k\ge3$, enumerate members $H$ and inspect their regular
components $P$ of degree $r$. If $r\ge\beta(k)$, use Theorem~\ref{thm:point} on
$P$ itself. Otherwise, for $3\le r<\beta(k)$, test for an induced
minor model of $M(k,r)$ in $P$ by trying all assignments to branch
sets or to the unused set. On success use Lemma~\ref{lem:double}.
Stop at the first successful component in either case.

This search terminates. If no degree reaches $\beta(k)$, some fixed
degree below it must occur with unbounded treewidth. That degree is
at least three, since paths and cycles have treewidth at most two.
The planar graph $M(k,r)$ is then guaranteed by the preceding argument.
We need no numerical treewidth threshold as input.

In both cases $K_k\into G$ if and only if $P\into X$. Output the
single instance $(H,X\sqcup(H-P))$ using~\eqref{eq:cancel}.
The search and all choices of regions depend computably on $k$
alone for the fixed class. The construction has an absolute polynomial
exponent in $n$. Membership was proved in Section~\ref{sec:intro}.
Together with the bounded-treewidth algorithm this proves the theorem.
\end{proof}

%% file: end.tex
\section{Subdivisions and the remaining question}\label{sec:scope}

Both reductions survive subdivisions for the same reason. To
recover a clique it suffices to find a particular connected subgraph
of the base whose vertices all have degree at least three. In the
density construction it is a largest $K$-connected induced subgraph
as in Section~\ref{sec:graph}. In the grid
construction it is the whole regular component.

Replace each edge $e$ of a connected graph $P$ by a path of positive
integer length $\lambda_e$, with fresh, pairwise disjoint interiors.
Write $P_\lambda$ for the result. Assume that no length used is a sum
of two or more lengths used, allowing repetitions. This holds, for
example, if all lengths lie in $[q,2q)$ for some $q\ge1$.

\begin{corollary}\label{cor:paths}
Let $\HH$ be recursively enumerable. Consider all representations
$P_\lambda$ of components of members of $\HH$ satisfying the length
condition. Then $\EMB(\HH)$ is $\W$-complete under deterministic
fixed-parameter many-one reductions if either
\begin{enumerate}[label=\textup{(\roman*)}]
\item the bases $P$ have unbounded degeneracy, or
\item the regular bases among them have unbounded treewidth.
\end{enumerate}
In particular the treewidth dichotomy holds if every component has
such a representation with a regular graph or a biclique as base.
\end{corollary}

\begin{proof}
Given $k\ge3$, enumerate members and test all such representations of
their components. This is effective since the base order and every
length are bounded by the order of the component. In case (i) we can
find a base meeting Theorem~\ref{thm:point}. In case (ii) we can use
either test from Section~\ref{sec:find}. We may simply try all tests.

Let $X$ be the resulting graph over $P$, using the disjoint union of
trials in the density case. Replace each edge of $X$ over $e$ by a
fresh path of length $\lambda_e$. A clique gives a section and this
extends to an embedding of $P_\lambda$, since distinct edges of $P$
use distinct edges of $X$.

Conversely, take a copy of $P_\lambda$ in the expanded host. In the
density case let $A$ be a maximum set inducing a $K$-connected
subgraph of $P$. In the grid case put $A=V(P)$. Every vertex of $A$
has degree at least three in $P_\lambda$ and hence maps to an original
vertex of $X$. Each path representing an edge of $P[A]$ thus traverses
whole replacement paths, since every new internal vertex has degree
two. By the length condition it traverses exactly one. We have an
embedding of $P[A]$ in $X$. This is precisely the copy needed in
Section~\ref{sec:graph} or Section~\ref{sec:regular} to recover a
clique. Expanding the host has parameter-bounded cost per edge.
Use~\eqref{eq:cancel} for the other components.

Finally $\tw(P_\lambda)\le\max\{2,\tw(P)\}$. To see this, for an
edge $uv$ replaced by $u=x_0,x_1,\ldots,x_s=v$, attach a chain of
bags $\{v,x_i,x_{i+1}\}$ for $0\le i<s$ to a bag containing $u,v$.
Thus unbounded treewidth in the last assertion forces unbounded
treewidth among regular bases or among biclique bases. The former
gives (ii), and the latter gives (i) by the bound $\tw(K_{s,t})\le\min\{s,t\}$,
obtained by adding the smaller side to each singleton bag of the larger side. The other direction uses
Theorem~\ref{thm:regular}(i).
\end{proof}

For example, start with any family of connected cubic graphs of
unbounded treewidth. Replace their edges independently by paths of length two
or three. If the resulting class is recursively enumerable, detection
is $\W$-complete by (ii), even though degeneracy is at most two.
Theorem~2(v) of the earlier note~\cite{regular}
uses a different hypothesis on a bounded-degree base and its shortest
edges. If lengths two and four occur together, a path of length four
may use two trial edges. The proof above then breaks down. Even for
simple cubic bases, arbitrary subdivision lengths remain a useful test
of the general conjecture for bounded degeneracy and unbounded
treewidth.

\Needspace{10\baselineskip}
\small
\raggedright
\phantomsection
\pdfbookmark[1]{References}{bibtoc}
\bibliographystyle{linkedtitles}
\bibliography{references}